\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.08in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{xcolor}
\definecolor{ink}{RGB}{22,65,101}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink]{hyperref}
\usepackage[nameinlink,noabbrev]{cleveref}
\hypersetup{pdftitle={Level-one cusp motives on smooth projective schemes over the integers},pdfauthor={Xuyang Peng}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}
\newcommand{\G}{\mathbb G}
\newcommand{\A}{\mathbb A}
\newcommand{\PP}{\mathbb P}
\newcommand{\LL}{\mathbb L}
\newcommand{\M}{\mathcal M}
\newcommand{\Mb}{\overline{\mathcal M}}
\newcommand{\OO}{\mathcal O}
\newcommand{\V}{\mathbb V}
\newcommand{\SG}{\mathfrak S}
\newcommand{\wt}{\widetilde}
\newcommand{\eps}{\varepsilon}
\newcommand{\Qell}{\Q_\ell}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\Proj}{Proj}
\DeclareMathOperator{\Tot}{Tot}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\Conf}{Conf}
\DeclareMathOperator{\CH}{CH}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\Pic}{Pic}
\DeclareMathOperator{\Alt}{Alt}
\title{\bfseries Level-one cusp motives on smooth projective\\ schemes over the integers}
\author{Xuyang Peng}
\date{}
\begin{document}
\maketitle

\begin{abstract}
We construct smooth projective schemes $Y_n$ over $\Z$, of relative
dimension $n$, compactifying the moduli of $n$-pointed smooth curves of
genus one for $n\ge 5$. For $n\ge6$ the sign projector for relabeling
cuts out, on the generic fiber, the level-one part of Scholl's Chow motive of weight
$n+1$. In particular, a smooth projective elevenfold over $\Z$ has the
two-dimensional representation of Ramanujan's $\Delta$ as its entire odd
cohomology. Its complementary relative Chow motive is Tate. More generally
we decompose $h(Y_n)$ over $\Z$ into Tate motives and twists of the sign
summands for smaller or equal label sets, with rational coefficients.
The construction resolves the compactification of Lekili and Polishchuk by
blowing up elliptic multiple-point strata in descending order of branch
number. Over $\Q$ this resolution records all ways of forgetting down to
at least six labels. The resulting projections reduce the intersection
pairings of a generating family of correspondences to scalar matrices.
\end{abstract}

\section{Introduction}\label{sec:intro}

Can a smooth proper scheme over $\Spec\Z$ have a nonzero off-diagonal
Hodge number? Wieland raised this question in a discussion of geometric
rationality~\cite{Wieland}. Its Hodge and Galois formulations appear
together in~\cite{MO}. As Buzzard and Petersen observed in the earlier
discussion, the moduli stack $\Mb_{1,11}$ of stable pointed curves
carries in degree eleven the cohomology of the weight-twelve cusp form
$\Delta$. Passing to a coarse
space introduces singularities. A resolution of the generic fiber would
still leave the problem of good reduction, in particular at $2$ and $3$.

We obtain a scheme by changing the compactification before resolving it.
Write $S=\Spec\Z$, let $h$ denote the relative Chow motive with rational
coefficients, and put $\LL=h^2(\PP^1_S)$. We use the convention in which
$\LL$ realizes to $\Q(-1)$ in degree two. Define $\tau(d)$ by
\[
 \Delta(q)=q\prod_{i\ge1}(1-q^i)^{24}=\sum_{d\ge1}\tau(d)q^d .
\]

\begin{theorem}\label{thm:eleven}
There is a smooth projective scheme $Y_{11}/S$ of relative dimension
eleven with geometrically connected fibers and a decomposition
\[
 h(Y_{11})\simeq A_{11}\oplus
       \bigoplus_{i=0}^{11}(\LL^{\otimes i})^{\oplus b_i},
 \qquad b_i=b_{11-i},
\]
where
\[
 (b_0,b_1,b_2,b_3,b_4,b_5)=
 (1,256565,8981479,33128987,57292269,87308464).
\]
The Betti realization of $A_{11}$ has types $(11,0)$ and $(0,11)$,
each with multiplicity one. Its $\ell$-adic realization is the
representation attached to $\Delta$. For every prime $p$,
\begin{equation}\label{eq:zeta}
 Z(Y_{11,\F_p},t)=
 \frac{1-\tau(p)t+p^{11}t^2}{\prod_{i=0}^{11}(1-p^i t)^{b_i}} .
\end{equation}
\end{theorem}

In particular $h^{11,0}=1$. We give a short proof of this Hodge assertion
immediately after the construction in Section~\ref{sec:resolution}.
The example also answers the geometric rationality question
in~\cite{Wieland}. It is not even unirational over $\C$. A dominant
rational map from projective space could first be restricted to a
generically finite one on a general linear section. In characteristic
zero it would pull back the top form to a nonzero form, regular in
codimension one by properness and hence regular everywhere.

\subsection{The general result}
Let $\pi:E\to\M_{1,1}$ be the universal elliptic curve. In characteristic
zero put $\V=R^1\pi_*\Q$ in Betti cohomology, with the analogous notation
for $\Qell$. Write $H^1_!$ for the image of compactly supported cohomology
in ordinary cohomology. At full level $N\ge3$ let $W_{N,r}$ be Scholl's
Chow motive on the desingularized $r$-fold Kuga--Sato variety
\cite[Sections 1 and 3]{Scholl}. We take all components over $\Q$ and
write $G_N=\GL_2(\Z/N\Z)$ for the group acting by changes of level basis.
Its invariants mean the image of the averaging projector.

\begin{theorem}\label{thm:general}
For every $n\ge5$ there is an $\SG_n$-equivariant compactification
$\M_{1,n}\subset Y_n$ over $S$, smooth and projective over $S$, with
geometrically connected fibers of dimension $n$. Put
\[
 e_n=\frac{1}{n!}\sum_{\sigma\in\SG_n}\sgn(\sigma)[\Gamma_\sigma],
 \qquad A_n=(Y_n,e_n).
\]
\begin{enumerate}
\item For $n\ge6$ there are isomorphisms of rational Chow motives over $\Q$
\begin{equation}\label{eq:comparison}
 (A_n)_{\Q}\simeq (\Mb_{1,n,\Q},e_n)
          \simeq W_{N,n-1}^{G_N}\qquad (N\ge3).
\end{equation}
Here the middle term uses rational correspondences on the stable stack.
In Betti and $\ell$-adic realizations,
\[
 e_n H^i(Y_n)=
 \begin{cases}
 H^1_!(\M_{1,1},\Sym^{n-1}\V)& i=n,\\
 0&i\ne n .
 \end{cases}
\]
The $\ell$-adic isomorphism on geometric generic fibers respects
$\Gal(\overline{\Q}/\Q)$.
\item Over $S$, the motive $h(Y_n)$ is a finite direct sum of motives
of the types listed below.
\begin{equation}\label{eq:list}
 \LL^{\otimes i}\quad(0\le i\le n),\qquad
 A_a\otimes\LL^{\otimes j}
 \quad(11\le a\le n,\ a\text{ odd},\ 0\le j\le n-a).
\end{equation}
\end{enumerate}
\end{theorem}

Thus every nonzero space of level-one cusp forms of weight $w$
has a smooth projective realization over $S$ of relative dimension
$w-1$. This is the least dimension for its untwisted realization, by
Hodge type $(w-1,0)$. The projector is defined over the entire base
using rational coefficients, including at primes dividing $n!$.
It treats all forms of a fixed weight together.

Section~\ref{sec:counts} computes the multiplicities of the summands with
nonzero realization. In particular, writing $S_w$ for the space of
cusp forms of weight $w$ for $\SL_2(\Z)$, one has
\begin{equation}\label{eq:hol}
 h^{a,0}(Y_n)=\binom{n-1}{a-1}\dim S_{a+1}
                 \qquad (1\le a\le n).
\end{equation}
The list \eqref{eq:list} allows $A_{13}$. Since $S_{14}=0$, its Betti
and $\ell$-adic realizations vanish. We leave open the vanishing of
$A_{13}$ modulo rational equivalence.

\subsection{Related work}
Deligne's construction of the parabolic cohomology of modular forms uses
auxiliary level and a compactification of a power of the universal elliptic
curve \cite[Sections 3--5]{Deligne}. Scholl~\cite{Scholl} constructed a
Chow projector at full level. His passage to levels one and two takes
invariants at higher level \cite[Section 4.2.0]{Scholl}. The smooth models
at full level are available after inverting the level. One can thus vary
the level to study good reduction one prime at a time. For the
distinction between the existence of everywhere good motives and
the geometric constraints imposed by a particular class of integral
models, see also Chenevier's study of hypersurfaces~\cite[Sections 1--2]{Ch}.
Our $Y_n$ and its
projector work simultaneously over $\Z$.

Consani and Faber~\cite{CF} introduced the sign projector on
$\Mb_{1,n}$ for the level-one cusp motive and proved the parabolic
cohomology formula. Petersen~\cite[Theorems 5.1 and 5.2]{Pet} developed
the construction for admissible covers at invertible level. We use
the same character. To compare the projectors modulo rational equivalence
we prove that restriction to the interior induces isomorphisms on projected
Chow groups after product with an arbitrary smooth projective variety.
An identity of graph cycles on powers of an elliptic curve then compares
the two different symmetry groups. This also yields the maps used in
the decomposition of the entire motive.

The geometric input is the terminal genus-one compactification in
Smyth's sequence~\cite{Sm1,Sm2}, in the integral form of Lekili
and Polishchuk~\cite{LP}. They identify the moduli problem with a
projective scheme for $n\ge5$. They also describe a blowup resolving
one forgetful map and use smooth projections to smaller spaces to
study rational singularities \cite[Propositions 1.6.1 and 1.6.3]{LP}.
Stevens~\cite[Theorems 3.2 and 4.1]{Stevens} gives symmetric equations
and a recursion for the versal deformation spaces of the elliptic
singularities. Ranganathan, Santos-Parker and Wise~\cite[Theorem D]{RSPW}
resolve the rational maps from the stable stack to Smyth's spaces by
radial alignment. Battistella and Di Lorenzo describe weighted blowups for
elliptic singularities with at most five branches~\cite[Theorem 2.16]{BDLw}
and compute integral Chow rings for modular compactifications with up to
six labels~\cite{BDL}. For the larger class of genus-one good moduli
spaces see also~\cite[Remark 3.4]{BDP}.

\subsection{The construction and the pairing}
Our blowups begin at the other end of the branch range. At an elliptic
$k$-fold point with $k\ge6$, keep a frame of the Hodge line and one mark
on each branch. The point maps to the vertex of a smaller affine cone.
After the vertex blowup the remaining blowups come from the base of a
line bundle. This proves smoothness by induction over $\Z$.
Over $\Q$ the result is the graph closure of all forgetful maps retaining
at least six labels. These projections give a way of reading the last
smooth curve in a sequence of exceptional strata.

To prove the decomposition we first generate Chow groups with arbitrary
auxiliary factors. The generators use the projections just described,
multiplied by boundary classes. We compute their pairings by restricting
both outputs to smooth curves. Among these pairings only relabelings
of the diagonal survive alternation on both factors. The resulting scalar
matrices split the motive by linear algebra. The passage back to $\Z$
uses the square-zero ideal of vertical correspondences.

\section{An integral resolution}\label{sec:resolution}

\subsection{The framed cone}
We specify the results of Lekili and Polishchuk used here. Numbering
refers to version 3 of~\cite{LP}. For a set $I$ of $n$ labels let
$U_I$ parametrize reduced connected projective curves $C$ of arithmetic
genus one with distinct smooth marked points $(p_i)_{i\in I}$ satisfying
\[
 h^0(C,\OO_C(p_i))=1\quad(i\in I),\qquad
 \OO_C\Big(\sum_{i\in I}p_i\Big)\ \text{ample},
\]
together with a frame of the Hodge line $\lambda=H^0(C,\omega_C)$.
These are conditions on geometric fibers, and the frame in families is
a relative trivialization. Ampleness means that every component carries
a label. We use a subscript $n$ in place of $I$ when the labels have
been ordered.

By \cite[Theorem 1.4.2]{LP} this framed space is an affine scheme
for $n\ge3$ over $S$, and also for $n=1,2$ over $\Q$.
For $n\ge5$ write $U_I=\Spec R_I$ with the positive grading of
\cite[Proposition 1.1.5]{LP}. It is standard graded over $\Z$.
Indeed the first two relations in (1.1.7) there with indices $4,5$
eliminate the two weight-two generators with unit coefficients.
In particular $U_5=\A^6_S$. Let $o_I$ be the vertex section defined
by the positive-degree ideal. By \cite[Definition 1.5.3 and
Theorem 1.5.7]{LP} we have
\[
 X_I=\Proj R_I=[(U_I\setminus o_I)/\G_m]
      =\Mb_{1,I}^{\,\infty}.
\]
For $n\ge5$ this is a projective \emph{scheme} over $S$, $X_5=\PP^5_S$,
and $U_I\setminus o_I\to X_I$ is the frame torsor.
The geometric fibers of $X_I$ are irreducible of dimension $n$ and
$\OO_{X_I}(1)=\lambda$. The integral version of the moduli description
is important here, since it gives an actual frame torsor also in
characteristics two and three.

The curves on $X_I$ have no separating nodes, each component carries a
mark, and the only singularities allowed are nodes and elliptic $k$-fold
points with $k<n$. A singular nodal curve is a polygon of rational curves,
including the one- and two-component cases. A curve with an elliptic
$k$-fold point consists of $k$ smooth rational components with one branch
each there and no other singularities. Indeed the delta invariant is $k$,
so separating the branches produces $k$ connected curves of genus zero.
Any edge in one of their trees would give a separating node.
For $k=1,2$ the singularities are respectively a cusp and a tacnode.
For $k\ge3$ they are the union of $k$ lines through the origin in
$(k-1)$-space, any $k-1$ independent. The curve at $o_I$ has one label on
each of $n$ branches. We use these descriptions from \cite[Section 1.5]{LP}.

\subsection{Strata and charts}
On either framed or unframed spaces let $F_l$, for $l\ge6$, denote the
locus where the curve has an elliptic point with at least $l$ branches.
This is closed over $S$. It is the image under the proper universal
curve of the locus where the fiber cotangent space has dimension at
least $l-1$, a closed rank condition on relative differentials. The
description by lines gives this criterion in all characteristics.
Put $T_l=F_l\setminus F_{l+1}$.

\begin{lemma}\label[lemma]{lem:chart}
Above a point of $T_k\subset X_I$ choose a frame and a transversal
$B\subset I$, one mark per component. For $k\ge6$ there is an open
neighborhood $W$ on the frame torsor with a smooth map $W\to U_B$
sending the chosen point to $o_B$. All the $F_l$ on $W$ are inverse
images of the corresponding loci on $U_B$. Moreover $X_I\setminus F_6$
is smooth over $S$.
\end{lemma}

\begin{proof}
Use the open on which the divisor of the marks in $B$ remains ample.
The curve and frame are unchanged on forgetting the other sections.
In the reverse direction the additional marks vary in the smooth locus
of the universal curve over $U_B$. From the fiber power of this locus
remove the diagonals and the old sections, impose the open conditions
$h^0(\OO_C(p_i))=1$ for the new sections, and restrict to the punctured
framed space for $I$. Semicontinuity applies since constants supply one
section. These operations are inverse in families, so the map is smooth.
The underlying curve also gives the assertion about the strata.

At an elliptic point with at most five branches retain five marks
meeting all components. The same argument maps smoothly to $U_5$,
including over its vertex. At a smooth or nodal curve use smoothness
of the stack of prestable curves over $S$ \cite[Tag 0E6W]{Stacks}.
Adding smooth distinct sections and a Hodge frame is smooth, and the
remaining conditions are open. This works also for a polygon with more
than five components. Smoothness descends from the frame torsor.
\end{proof}

\subsection{Blowing up in descending order}
Starting with $X_I$, for $l=n-1,n-2,\ldots,6$ blow up the reduced closure
of the inverse image of $T_l$ in the current space, omitting empty centers.
The previous modifications are over $F_{l+1}$, so the inverse image used
here is still a copy of $T_l$. Denote the result by $Y_I$.
The construction is equivariant under all bijections of label sets.

\begin{lemma}\label[lemma]{lem:line}
For $k=|B|\ge6$ apply the same procedure to $U_B$ starting with $l=k$.
The resulting scheme $\wt U_B$ is the total space over $Y_B$ of the
pullback of $\OO_{X_B}(-1)$. The preimage of $o_B$ is its zero section.
\end{lemma}

\begin{proof}
The first center is $o_B$. For any degree-one generator $x$ the blowup
chart is the subalgebra of $R_B[1/x]$ generated by $R_B$ and the ratios
$y/x$ with $y$ of degree one. This subalgebra is
\[
                 (R_B[1/x])_0[x].
\]
The ratios generate the degree-zero ring and powers of $x$ have distinct
degrees. The chart is thus a polynomial ring over the corresponding
chart of $X_B$. The fiber coordinates transform by $y=(y/x)x$,
so the first blowup is $\Tot_{X_B}(\OO_{X_B}(-1))$.

Two facts control all later centers. Blowups commute with flat base
change. Reduced closure commutes with smooth pullback, since a smooth
map is open and a smooth scheme over a reduced scheme is reduced.
For $l<k$ the lifted $T_l$ after the first blowup is the punctured
line over $T_l$ on $X_B$. Its reduced closure is the full line over
the reduced closure on $X_B$. Indeed the punctured line is dense in
the line over each point of the stratum, and one can then take the
closure by smooth pullback. Blowing up this center pulls the line
back to the blowup of its base. At each stage the next stratum still
lifts to the punctured line over the corresponding lifted stratum on
the base. This proves the assertion by induction, including the claim
along the zero section.
\end{proof}

\begin{proposition}\label[proposition]{prop:smooth}
The morphism $Y_I\to S$ is smooth and projective of relative dimension
$n$ with geometrically connected fibers.
\end{proposition}

\begin{proof}
Projectivity follows from the construction. Induct on $n$, starting at
$X_5$. Away from $F_6$ apply Lemma~\ref{lem:chart}. Over a point of
$T_k$ pull back to the chart $W$ of that lemma. The compatibility
of reduced closures and blowups with smooth pullback shows that the
result over $W$ is
\begin{equation}\label{eq:chart}
                          W\times_{U_B}\wt U_B .
\end{equation}
There are no higher centers on $W$. The scheme in \eqref{eq:chart} is
smooth over $\wt U_B$, which is smooth over $S$ by
Lemma~\ref{lem:line} and induction since $k<n$. Smooth descent proves
the assertion at every point over the stratum. In particular every
center in this proof was formed over $S$.

The geometric generic fiber is integral, since the blowups are proper
birational modifications of an integral variety and commute with flat
extension to $\overline\Q$. Its dimension is $n$. Geometric component
counts are locally constant in a proper smooth family
\cite[Tag 0E0N]{Stacks}, and every nonempty open of $Y_I$ has open
image in $S$. This gives connectedness and the stated dimension.
\end{proof}

\begin{corollary}\label[corollary]{cor:hodge}
One has $h^{11,0}(Y_{11,\C})=1$.
\end{corollary}

\begin{proof}
Over $\C$ the target $X_{11}$ has rational singularities and trivial
dualizing line by \cite[Corollary 1.5.14 and Proposition 1.6.3]{LP}.
For the resolution $g:Y_{11}\to X_{11}$ we have
$Rg_*\OO_{Y_{11}}=\OO_{X_{11}}$. Duality gives
\[
 h^0(Y_{11},\omega_{Y_{11}})=h^{11}(Y_{11},\OO)
   =h^{11}(X_{11},\OO)=h^0(X_{11},\omega_{X_{11}})=1 .
\]
\end{proof}

\section{Simultaneous forgetting}\label{sec:graph}

We work over $\Q$ from now until the descent in
Section~\ref{sec:split}. Write $M_I=\M_{1,I}$ and $M_n=\M_{1,n}$.
We need two features of the resolution. The exceptional fibers come
with an intrinsic labeling by branches, and all forgetful maps to
resolutions with at least six labels extend everywhere.

\subsection{Restriction of a frame}
For $A\subseteq I$, $|A|\ge6$, there is a homogeneous map
$u_A:U_I\to U_A$ extending forgetting on the smooth-curve open.
To recall the formula, choose a reference label $0\in A$. For
$i\ne0$ choose a function $h_{0i}$ with at most simple poles at
$p_0,p_i$ whose product with the framed differential has residues $1,-1$
there. It is unique up to an additive constant. The array
$h_{0i}(p_j)$ for $j\notin\{0,i\}$, taken modulo row constants, gives
a closed embedding by \cite[Corollary 1.1.8]{LP}. Restrict this array
to $A$. On the dense smooth open this forgets the complementary marks.
Consequently it lands in $U_A$ everywhere, is independent of the
reference label, and the maps are transitive. Here the cones are
integral by \cite[Proposition 1.5.13]{LP}.

\begin{lemma}\label[lemma]{lem:vertex}
On a nodal polygon $u_A$ contracts the chains of components carrying
no label of $A$. On an elliptic multiple-point curve it retains just
the branches meeting $A$, glued at an elliptic singularity. In
particular
\begin{equation}\label{eq:sep}
 u_A(x)=o_A
 \quad\Longleftrightarrow\quad
 \begin{gathered}
 x\text{ has an elliptic multiple point and the labels}\\
 \text{in }A\text{ lie on pairwise distinct branches.}
 \end{gathered}
\end{equation}
\end{lemma}

\begin{proof}
The functions with both poles retained are constant on each discarded
chain. They descend at its new node, and the differential descends
since the two remaining residues are opposite.

At an elliptic $k$-fold point choose parameters $t_i$ on the normalized
branches so that the completed local ring is the subring of
$\prod_i\overline\Q[[t_i]]$ given by equality of constants and
$\sum_i f_i'(0)=0$. For the $k$ generic lines this follows by scaling
the directions in their unique dependence and comparing colengths,
both equal to $k$. The same description follows for the cusp and
tacnode from their plane equations. The differential has double poles
and zero residues, with equal leading coefficients in these parameters.
Indeed the residue pairing with tuples in the local ring has these
conditions as its annihilator on principal parts. The functions
$h_{0i}$ for $i\in A$ are constant on discarded branches. Hence on the
remaining branches the functions still satisfy the displayed gluing
condition and the differential gives the corresponding frame. The
restricted array is exactly that of the asserted curve. The vertex is
characterized by having one label per branch.
\end{proof}

\subsection{Coordinates on a stratum}
Let $P$ partition $I$ into $k<n$ nonempty blocks. Put
\[
 C_P=
 \left(\prod_{D\in P}\Conf_{|D|-1}(\A^1\setminus\{0\})\right)/\G_m ,
\]
where the points are ordered and dilation is simultaneous.
We use $\Conf_0=\Spec\Q$. Setting one extra coordinate equal to $1$
identifies $C_P$ with an open subset of $\A^{n-k-1}$.

Let $T_P$ be the locus in $X_I$ of curves with an elliptic $k$-fold
point and branch partition $P$. We take reduced structures on strata.
For $k\ge4$ the condition of at least $k$ branches is detected by
embedding dimension. On the nonnodal locus of embedding dimension two,
the lengths of the singular scheme defined by the first Fitting ideal
of relative differentials are $2,3,4$ for a cusp, tacnode and ordinary
triple point, respectively. These are the lengths of the plane Jacobian
quotients in characteristic zero. They are upper semicontinuous because
the relative singular scheme is finite. This gives a filtration by
branch count down to one. At a fixed count the partition is locally
constant, as can also be seen in the chart below.

\begin{lemma}\label[lemma]{lem:product}
For a transversal $B$ of $P$ the inverse image of $T_P$ in $Y_I$ is
\[
 \begin{cases}
 C_P\times Y_B & k\ge6,\\
 C_P & k\le5.
 \end{cases}
\]
For $k\ge6$, after indexing the labels of $Y_B$ by blocks of $P$,
the projection to $Y_B$ is independent of the transversal. In
particular the group of permutations within blocks acts only on $C_P$.
\end{lemma}

\begin{proof}
In the framed ample chart with retained set $B$, the curves of branch
count $k$ map to $o_B$. This description works also for $k\le5$ over
$\Q$ by \cite[Theorem 1.4.2]{LP}. The smooth locus of the curve there
is a disjoint union of $k$ affine lines. Each has origin the retained
point and an affine coordinate with differential the chosen frame.
The remaining marks on a given line have precisely the configuration
space in the formula for $C_P$. The assignments to lines are open and
closed in the fiber. Changing the frame scales all the coordinates by
the same scalar. For $k\ge6$ the resolved chart \eqref{eq:chart}
adds the factor $Y_B$ over the vertex, with dilation acting trivially
on it by Lemma~\ref{lem:line}. Taking the quotient gives the formula.

We show why exchanging a retained mark and a second mark on its line
leaves the $Y_B$ coordinate unchanged. Over $U_B$ add one smooth section
$z$, allowing $z=p_b$ for a fixed $b\in B$. Require both the original
tuple and the tuple with $p_b$ replaced by $z$ to define objects of
$U_B$. Call this space $D$. The two maps $d_0,d_1:D\to U_B$ are smooth,
since exchanging the two alternatives is an involution and $d_0$ is
open in the smooth locus of the universal curve. They pull back the
same branch-count strata. The two pulled-back resolutions are therefore
canonically identified, stage by stage.

Over the first vertex with $z$ on the line of $b$, the second map
also lands at the vertex. The second lifted projection gives a morphism
\[
                \A^1\times Y_B\longrightarrow Y_B .
\]
At the origin it is the identity. In fact pulling the common resolution
back along the section $z=p_b$ via its first description gives
$\wt U_B$, and the two maps from it coincide on the dense unmodified
open, hence everywhere. Equivariance under dilation of the affine
coordinate, with trivial action on both copies of $Y_B$, gives the
identity for every $z$. Restricting to distinct marks and adding the
other sections by smooth pullback proves the assertion for a single
exchange. Such exchanges connect all transversals.
\end{proof}

For example, when $n=7$ the only center consists of the
$\binom{7}{2}=21$ points specified by the pair of marks on the same
branch. Each has inverse image $Y_6=X_6\simeq\operatorname{Gr}(2,5)$
by \cite[Proposition 1.7.1]{LP}. For $n=8$ consider instead a
seven-branch point. Its inverse image is the already resolved $Y_7$.
The two possible choices of which mark to keep on the double-marked
branch yield the same identification of that fiber with $Y_7$.

\begin{proposition}\label[proposition]{prop:graph}
For $|I|\ge6$ the scheme $Y_I$ is the closure of the image of $M_I$ in
\[
                   \prod_{\substack{A\subseteq I\\ |A|\ge6}} X_A
\]
under simultaneous forgetting. In particular there are compatible
morphisms $f_A:Y_I\to Y_A$ for all these $A$.
\end{proposition}

\begin{proof}
Induct on $|I|$, starting at six. Wherever $u_A$ misses the vertex
it projectivizes to a map to $X_A$. At a base point extend $A$ to
a transversal $B$ as permitted by \eqref{eq:sep}. We have $|B|<|I|$.
On \eqref{eq:chart} project to $\wt U_B$ and then to $Y_B$ by the
line bundle projection. Use the $X_A$ coordinate of $Y_B$ given by
induction. This extends the desired map on the chart. The extensions
agree on overlaps by density and separatedness, and descend along
the frame torsor.

To see the closed immersion, work locally on the first factor $X_I$,
including smooth base change to a framed chart. The morphism
$\wt U_B\to U_B\times Y_B$ is a closed immersion by the incidence
description of the line bundle in Lemma~\ref{lem:line}. By base change
the resolved chart embeds in $W\times Y_B$. By induction the coordinates
indexed by subsets of $B$ embed $Y_B$, and these are exactly the maps
constructed above, by agreement on the dense open. Adding the remaining
coordinates preserves the closed immersion. Off the centers the first
coordinate suffices. This proves the assertion by descent. Projection
onto all coordinates indexed by subsets of $A$ gives $f_A$.
\end{proof}

We record the rule on $C_P\times Y_B$. If $A$ meets each block at most
once, extend it to a transversal. By Lemma~\ref{lem:product}, $f_A$
is the corresponding forgetful map on the second factor, with its labels
indexed by blocks. If $A$ meets a block twice, its image in $X_A$
is elliptic singular by Lemma~\ref{lem:vertex}. These two alternatives
will determine the supports of the pairings in Section~\ref{sec:split}.

\section{Alternating cycles and modular forms}\label{sec:alt}

All Chow groups in the sequel have rational coefficients. We allow a
smooth auxiliary factor $T$ with trivial action of the label group.
We use ordinary Chow groups for Deligne--Mumford stacks. For localization, homotopy invariance and intersections
we use \cite[Theorem 2.1.12 and Section 4.3]{Kresch}. On a finite
group quotient stack the pullback to the cover identifies rational
Chow groups with invariants by transfer. For smooth proper stacks
we compose rational Chow correspondences by
the diagonal Gysin map, as in \cite[Section 2, Theorem 2.1]{Toen}.
We write $\CH$ for the direct sum in all degrees.

\subsection{Removing the boundary}
\begin{lemma}\label[lemma]{lem:restriction}
For $m\ge6$, and for $D=Y_m$ or $\Mb_{1,m}$, restriction induces an
isomorphism
\begin{equation}\label{eq:rest}
 e_m\CH(D\times T)\ \xrightarrow{\ \sim\ }\ e_m\CH(M_m\times T).
\end{equation}
\end{lemma}

\begin{proof}
Restriction is surjective by localization and projection. We show
that cycles pushed from the boundary vanish after alternating.
In using an invariant filtration, we can work on a single stratum
of each orbit and use its stabilizer. Indeed if a transposition in
the stabilizer fixes a class, its full alternating average vanishes.
The functor of applying a rational group projector is exact.

First consider the elliptic multiple-point locus of $Y_m$. For each
partition $P$ a block contains two marks. Exchanging them fixes the
Chow groups of the inverse image of $T_P$ times $T$. In fact by
Lemma~\ref{lem:product} the exchange acts only on $C_P$, and pullback
from the other factors is surjective by homotopy invariance and
localization for an open subset of affine space. Filter by branch
number to dispose of this closed locus.

On the stable stack, consider instead the closed locus of curves with
a separating edge in their dual graph. A terminal rational component
of a tree away from the genus-one core has $b\ge2$ labels. The usual
finite graph cover of this stratum, obtained by labeling the flags at
nodes, has a factor $\M_{0,b+1}$ for that component. It is an open
subset of affine space, by fixing three special points. A transposition
of the $b$ labels lifts to the cover, acts only on that factor and
therefore fixes its Chow groups with the other factors. Finite
pushforward is surjective with rational coefficients. Filtering by
the number of edges proves the assertion on this locus.

In both spaces the remaining boundary consists of nodal polygons. For a
fixed labeled graph, marking the branches of the nodes gives a cover by
a product of $\M_{0,b+2}$, one factor for each component with $b$ marks,
with quotient by the finite graph automorphism group. If some $b\ge2$,
the preceding transposition argument applies again. It remains to
treat polygons with a single mark on every component. Their strata are
points. Two polygons differing by an adjacent exchange of labels are
rationally equivalent in either compactification. Merge the adjacent
components and vary the cross ratio of the two attaching flags and the
two labels. At the two splittings with one flag and one label on each
side we get the two polygons. On the stable stack this is the gluing
map from $\Mb_{0,4}=\PP^1$. On $Y_m$ use properness to extend the
map from $\M_{0,4}$ to $\PP^1$ and nodal gluing to identify these two
values. The image lies in the boundary in both cases. Taking products
with classes on $T$ proves the required cancellation. Applying
localization by node count on the polygon locus finishes the proof.
\end{proof}

\begin{corollary}\label[corollary]{cor:stable}
The projected closure of the graph of the common open $M_m$ between
$Y_m$ and $\Mb_{1,m}$ and its transpose are inverse isomorphisms of
the two alternating summands.
\end{corollary}

\begin{proof}
The graph closure is equivariant. Over the open on either side it is
the ordinary graph, by separatedness and the common open immersion.
The projected composites thus restrict to the sign projectors on the
products of interiors. Restriction to the product of interiors is
injective on correspondences projected on both sides by two applications
of Lemma~\ref{lem:restriction}. Its proof works unchanged with a smooth
Deligne--Mumford auxiliary factor.
\end{proof}

\subsection{An identity of relative graph cycles}
Set $r=m-1$. The complement of the diagonals among the points
$0,x_1,\ldots,x_r$ on $E^r$ over $\M_{1,1}$ identifies with $M_m$.
Here and below a power of an elliptic family is taken over its base.
Permuting all $m$ points and then translating the new first point to
zero gives an action of $\SG_m$ on the whole power. This is the
action used in~\cite{CF}. Denote inversion in the $i$-th coordinate
by $\iota_i$.

\begin{proposition}\label[proposition]{prop:graphid}
For the universal elliptic curve over $\M_{1,1}$, or after full-level
base change, the following equality holds in relative Chow
correspondences on $E^r$.
\begin{equation}\label{eq:id}
     e_m=\Alt_{\SG_r}\prod_{i=1}^r\frac{1-\iota_i}{2}.
\end{equation}
The group algebra acts by graphs and $\Alt_{\SG_r}$ is the normalized
alternating sum.
\end{proposition}

\begin{proof}
For a map $x$ to the elliptic curve over its base put $H(x)=x^*[0]$
and set
\[
                 D(x,y)=H(x+y)-H(x)-H(y).
\]
The class $H(0)$ vanishes since the discriminant trivializes the
twelfth power of the Hodge line. The theorem of the cube for the
symmetric line bundle of the zero divisor makes $D$ symmetric and
biadditive. More explicitly, rigidify the line by subtracting the
pullback of its restriction at zero. This does not change its rational
class, and the cube identity gives additivity in the first argument,
hence also the second. One may check these equalities on the stack
after finite étale full-level pullback, which is injective by transfer.

Write $x_0=0$ and use $x_1,\ldots,x_r$ and $y_1,\ldots,y_r$ on the
two copies of $E^r$. The graph indexed by $\sigma$ has class
\[
 \prod_{i=1}^r H(y_i-x_{\sigma(i)}+x_{\sigma(0)}),
\]
as the $r$ equations successively specify the $y_i$. Expand the
$i$-th factor as
\[
 H(y_i)+H(x_{\sigma(i)}-x_{\sigma(0)})
     -D(y_i,x_{\sigma(i)}-x_{\sigma(0)}).
\]
Fix a choice of summands in the product. If it contains a middle
summand, take the first such $i$ and exchange $\sigma(i)$ and
$\sigma(0)$. Their diagonal is unchanged and all other factors have
equal restrictions to it. These terms cancel by the projection
formula. Of the remaining terms, any involving some $H(y_i)$ uses
at most $r-1$ input labels after expanding by biadditivity. Two unused
labels can be exchanged, so the alternating sum is zero.

For the last terms put $c_j=(-D(y_i,x_j))_{i=1}^r$, so $c_0=0$.
The normalized sum is
\[
 \frac1{(r+1)!}\sum_{\sigma\in\SG_{r+1}}\sgn(\sigma)
        \prod_{i=1}^r(c_{\sigma(i)}-c_{\sigma(0)})_i
       =\frac1{r!}\det(c_1,\ldots,c_r).
\]
Indeed for each fixed value of $\sigma(0)$ the signed determinant
equals that of the matrix with columns $(1,c_j)^t$, by subtracting
the pivot column from the others. Finally
$(H(y-x)-H(y+x))/2=-D(y,x)$, so the determinant divided by $r!$
is precisely the graph average on the right of \eqref{eq:id}.
\end{proof}

We give two consequences that will also be used for the entire
motive. First, restriction gives
\begin{equation}\label{eq:config}
 e_m\CH(E^r\times T)\ \xrightarrow{\ \sim\ }\ e_m\CH(M_m\times T).
\end{equation}
Indeed a cycle supported on the omitted diagonals is a sum of classes
pushed from diagonals, each fixed pointwise by a transposition.
Second, on $M_m\times T$ the sign projector kills pullbacks from any
proper nonempty subset of the marks. Choose the origin among the
retained marks and lift a class from the smaller open to the smaller
power. Its pullback is fixed by inversion in an omitted coordinate,
so \eqref{eq:id} applies. Also, simultaneous negation of the coordinates
is 2-isomorphic to the identity on the total stack via $[-1]$ on the
elliptic curve. Hence for $r$ odd the right side of \eqref{eq:id}
acts by zero over $\M_{1,1}$. By \eqref{eq:config} and
\eqref{eq:rest} this gives $A_m=0$ over $\Q$ for even $m\ge6$,
by applying the assertion with $T=Y_m$ to the diagonal.

\subsection{Comparison at auxiliary level}\label{sec:scholl}
Fix $N\ge3$. Write $E_N\to B_N$ for the universal elliptic curve with
a basis of $N$-torsion, and $K$ for the smooth projective resolution
of the compactified $r$-fold power of \cite[Sections 1--3]{Scholl}.
Let $p$ be Scholl's projector for the character $\eps$ of
\[
             \big((\Z/N\Z)^2\rtimes\mu_2\big)\wr\SG_r
\]
that is trivial on translations, negative on each inversion and sign
on permutations. The group $G_N$ lifts through the canonical centers
of the resolution. It normalizes this action preserving the character,
so its averaging projector $p_G$ commutes with $p$.

\begin{lemma}\label[lemma]{lem:scholl}
Restriction induces an isomorphism
\[
                 p\CH(K\times T)\ \xrightarrow{\ \sim\ }\
                 p\CH(E_N^r\times T).
\]
\end{lemma}

\begin{proof}
We use Scholl's filtration of the boundary
\cite[proof of Theorem 3.1.0]{Scholl}, in the detailed equivariant form
of \cite[Proposition 7.3.0.2 and Section 7.4.1]{SchollChapter}.
We give the argument on Chow groups with the factor $T$. We may
extend scalars to split the cusps and descend by transfer.
Over each cusp the original fiber is a power of a Néron $N$-gon.
Near a point with $s$ nodal coordinates the corresponding equations
are $x_i y_i=t$ for a common base parameter $t$. Scholl blows up the
proper transforms of the loci with at least $s$ nodal coordinates,
from $s=r$ down to $2$.

On the unmodified part, the strata with zero or one nodal coordinate
are disjoint unions of split tori. A component stabilizer contains
an inversion adjusted by a level translation, since translations
act transitively on the polygon components and on the nodes. This
element has character $-1$. It acts trivially on the Chow group of
the component times $T$, which is generated from $T$.

For the exceptional part, the successive differences of Scholl's
filtration are fibrations over the transformed center components.
For a component with $s\ge2$ nodal coordinates its stabilizer contains
a subgroup $\mu_2\wr\SG_s$ acting trivially on the component. Locally
over this base the fibration is equivariantly a product with
\[
 P'_s=\{[x_1:y_1:\cdots:x_s:y_s]\in\PP^{2s-1}
          \mid x_i y_i\text{ all equal, at most one pair zero}\}.
\]
The flips exchange $x_i$ and $y_i$. In each nodal coordinate take
the reflection of the polygon fixing the specified node. It has the
form $(b,-1)$ in the dihedral action, with the translation $b$ chosen
for that node, so this works also for even $N$. The translations have
trivial character. Thus the restricted character is the product of
the flip signs times the sign of the permutation.
If one pair is zero, flipping it fixes that stratum pointwise. For
common product nonzero the locus is a split torus, as one sees by
setting $x_1=1$ and using $y_1,x_2,\ldots,x_s$ as coordinates. A flip
preserves it. For common product zero with no zero pair, each component
is a split torus. On the component where all $y_i=0$, a transposition
preserves the component and has character $-1$. All other components
are conjugate to this one. In each case the indicated element fixes
Chow groups with the base and $T$.

Stratify the center component by local trivializations and use
localization. The projected group vanishes for the subgroup, hence
also after taking the orbit of the component and projecting for the
full group. Localization along the exceptional filtration and then
on the entire boundary proves the claim.
\end{proof}

On the smooth family, translation by any torsion section $t$ acts
trivially on rational Chow groups even after product with $T$. Indeed
$H(y-x-t)=H(y-x)$ by biadditivity and $N^2H(t)=H(Nt)=0$.
Consequently $p$ acts there by the right side of \eqref{eq:id}.
The map $B_N\to\M_{1,1}$ is a $G_N$-torsor, so taking invariants
gives the Chow groups over the stack. We obtain
\begin{align*}
 p_Gp\,\CH(K\times T)&\simeq e_m\CH(E^r\times T)\\
                     &\simeq e_m\CH(M_m\times T)
                       \simeq e_m\CH(Y_m\times T).
\end{align*}

All maps here commute with correspondences in smooth projective
auxiliary factors. For restriction and finite étale pullback this
follows by flat base change for the proper pushforwards in the
auxiliary variables and compatibility with intersection. The inverse
isomorphisms then commute as well. For clarity, in codimension
$\dim T$ for equidimensional $T$, the two extreme groups are morphisms from
$h(T)$ to the two projected motives. Naturality extends to summands
of $h(T)$ by applying their projectors. Evaluation on the two
identities, using $T=K$ and $T=Y_m$, yields mutually inverse
correspondences.
Together with Corollary~\ref{cor:stable} this proves \eqref{eq:comparison}.
Scholl's Theorem 1.2.1 identifies the realization with parabolic
cohomology at full level. Taking $G_N$-invariants commutes with the
image of compactly supported cohomology in ordinary cohomology and
descends both to level one. This proves part (1) of
Theorem~\ref{thm:general}.

\section{Generators for the full motive}\label{sec:gen}

We now construct a split surjection from a sum of the objects
in \eqref{eq:list}. Throughout this section $T$ can be any smooth
projective variety over $\Q$. The freedom to use $T=Y_n$ will turn
generation of cycles into a splitting.

\subsection{Generation on the smooth-curve open}
\begin{proposition}\label[proposition]{prop:open}
The group $\CH(M_I\times T)$ is spanned by pullbacks from $T$ and
pullbacks of
\[
                e_a\CH(M_A\times T),\qquad
                  A\subseteq I,\quad a=|A|\ge11\ \text{odd},
\]
under forgetting, with the identity on $T$.
\end{proposition}

\begin{proof}
For $1\le |I|\le10$ we use the result of Belorousski and the
Chow--Künneth generation argument in \cite[Theorem 5.1 and
Section 5.2]{CL}. Over $\overline\Q$ the rational Chow ring of
$M_I$ is $\Q$ and exterior product with any auxiliary factor is
surjective. Thus every class on the product comes from $T$.
The cycle expressing this and the required rational equivalences
descend to a finite extension of $\Q$. Taking the trace divided by
the degree proves the result over $\Q$. In particular
\eqref{eq:rest} gives $A_m=0$ over $\Q$ for $6\le m\le10$.

Induct on $|I|$. In a rational representation of the symmetric group
the images of $1+(ij)$ span the kernel of the sign projector. Indeed
the quotient by their sum is sign-isotypical, and the projector kills
the sum. The sign part itself is among the indicated generators when
$|I|$ is odd, and vanishes for even $|I|$ by \eqref{eq:id}.
It suffices to handle classes invariant under a single transposition.

Choose an origin outside the exchanged pair $x,y$. Lift the class
to the power of the universal elliptic curve, with factor $T$, and
average the lift under the exchange. Regard the remaining coordinates
and $T$ as base parameters. The quotient in $x,y$ is the relative
symmetric square. The quotient map to this square is finite flat
of degree two. Pullback after pushforward is the sum of the identity
and the exchange, by the two generic components of the fiber product.
Hence the invariant lift comes from the square. Addition exhibits the symmetric square as a
$\PP^1$-bundle over the elliptic curve. Indeed, under the identification
of $\Pic^2$ with the elliptic curve using the origin, this is the
bundle of complete linear systems of degree two. A normalized
Poincar\'e bundle exists by the section, and the rank of the direct
image is two by Riemann--Roch and base change. The section of pairs containing the
origin has relative degree one. Its class and $1$ form a basis over
the Chow ring of the target by the projective bundle formula. On the
configuration space the section drops out. We are left with the pullback
of a class by the sum $x+y$.

This pullback, on the configuration open, is the sum of the pullbacks
by $x$ and by $y$ minus the pullback by $0$. Indeed, writing $z$ for
the target variable, the difference of the four graphs is
\begin{align*}
 H(z-x-y)-H(z-x)-H(z-y)+H(z)
    &=D(x,y)\\
    &=H(x)+H(y)-H(x-y).
\end{align*}
All three divisors on the right miss the configuration open.
Intersect the graph identity with the class in question and push along
the proper $z$ factor. Each term now omits a mark. The term at zero
uses the section of the full power, so it is defined before any
restriction to distinct points. Induction on the smaller label sets
proves the proposition.
\end{proof}

\subsection{Flags of partitions}
Fix $|I|=n\ge6$. Let $D_P$ be the prime divisor obtained by closing
$C_P\times Y_B$ in $Y_I$ for a partition with $6\le |P|<n$.
Consider the open
\[
        V=\bigcup_{\substack{A\subseteq I\\ |A|\ge6}}f_A^{-1}(M_A),
        \qquad Z=Y_I\setminus V .
\]
To describe these two loci, apply Lemma~\ref{lem:product} recursively
to its second factor. At each step the new labels are blocks of the
previous partition. One eventually reaches a smooth marked elliptic
curve, a nodal polygon, or an elliptic singularity with at most five
branches. By the rule following Proposition~\ref{prop:graph} the first
outcome describes exactly $V$. In fact one can choose one mark in
each terminal block to recover the terminal smooth curve. For the other
two outcomes every retained subset of size at least six has singular
output.

Let $F=(P_1,\ldots,P_d)$ be a flag of successive strict coarsenings
starting from the discrete partition $P_0$ of $I$ and ending with
$t=|P_d|\ge6$ blocks. Write $P_i/P_{i-1}$ for the partition of
the preceding blocks and $|F|=d$. For the empty flag put $t=n$.
The corresponding stratum of $V$ is
\begin{equation}\label{eq:flag}
 V_F=\left(\prod_{i=1}^d C_{P_i/P_{i-1}}\right)\times M_{P_d},
                  \qquad \dim V_F=n-d.
\end{equation}
Here $P_d$ in the subscript of $M$ is a set of $t$ labels.
On $V_F$, $f_A$ takes values in $M_A$ precisely when the labels of
$A$ lie in distinct terminal blocks. Then the map is projection to
$M_{P_d}$ followed by forgetting and relabeling.

On $Z$ the corresponding products end in a configuration space $C_P$
or a polygon stratum. Hence $\CH(Z\times T)$ is generated over
$\CH(T)$ by the closures of the strata of $Z$. To justify localization
here, first filter by the outer branch count as in
Lemma~\ref{lem:restriction}. Inside each difference use the same
filtration on the remaining factor of Lemma~\ref{lem:product}, using
node count on the nodal open. Each product has Chow groups generated
from $T$ by homotopy invariance, localization and the finite graph covers
of the polygon strata. The exterior products with the closures of the
strata lift the generators at each stage.

\begin{lemma}\label[lemma]{lem:flags}
On $V$ the divisors $D_P$ have simple normal crossings. The divisors
through a point of $V_F$ are those indexed by $F$. Furthermore, in
$\CH(V)$ every monomial in the divisor classes is a linear combination
of the classes of flag closures of the corresponding codimension.
\end{lemma}

\begin{proof}
Work near an outer partition $P$ with $k$ blocks and a chosen transversal
$B$. Suppose a stratum $T_Q$ with $|Q|\ge6$ specializes to $T_P$.
Every $Q$-transversal remains separated at $P$, by \eqref{eq:sep}
and closedness of the vertex condition. Any two labels in distinct
$Q$-blocks can occur in such a transversal. Thus $P$ refines $Q$.
There are finitely many partitions, so we can shrink the chart to
exclude all other types with at least six blocks.

In \eqref{eq:chart} the divisor $D_P$ is the pullback of the zero
section in the line bundle over $Y_B$. The other divisors present
are pulled back from the divisors $D_{Q/P}$ on $Y_B$. To see this,
off the zero section the type of a coarsening $Q$ is determined by
its restriction to $B$, since the retained marks still meet every
component. The lifted strata there are the pullbacks of the corresponding
strata on the smaller resolution. Taking their closures fills the line
over their closures, as in Lemma~\ref{lem:line}. Consequently induction
on $n$ proves the normal crossings assertion and identifies the divisors
through the point. Each local branch just described is labeled by a
distinct global partition. The assertion descends along the smooth
chart. The product of the distinct divisors in a flag, on $V$, is
therefore the class of $\overline{V_F}$ in $V$ with multiplicity one.
Indeed every point with a longer flag containing $F$ lies in that
closure by the local normal crossings coordinates.

For self-intersections observe that each divisor line restricts to
zero in $\Pic(V_F)\otimes\Q$. For the outer zero section its normal
line on the framed chart is pulled back from $\OO_{X_B}(-1)$.
The chart admits a section along the stratum by normalizing one extra
coordinate to $1$. If there is a next elliptic stratum, the same
normalization there trivializes the Hodge line on that factor. On a
smooth terminal curve the discriminant trivializes its twelfth power.
The other incident divisors come from $Y_B$, so apply induction.
Nonincident divisors miss $V_F$.

Multiply a flag closure by one divisor class. Since the class restricts
to zero on the stratum, the result comes by localization from a cycle
of codimension one on the closure supported off that stratum. Every
component of the required dimension there is the closure of a flag with
one more member. Repeating gives the assertion for all monomials.
\end{proof}

\subsection{A split surjection}
Define $D_F=\prod_{P\in F}[D_P]$ on $Y_I$, with $D_\varnothing=1$.
We use correspondences of codimension $\dim X$ on $X\times Y$
as morphisms $h(X)\to h(Y)$, acting by pushforward to $Y$ after
intersection. A source twist by $\LL^{\otimes d}$ increases the
codimension of the correspondence by $d$.

Let $P^{\rm src}$ be a finite direct sum, one summand for each of
the following maps into $h(Y_I)$, and denote their sum by $u$.
\begin{itemize}
\item Include $D_F$ for every flag, and the closure class of every
stratum of $Z$. A class of codimension $i$ gives a map from
$\LL^{\otimes i}$.
\item For each flag $F$ and each $A\subseteq I$ of odd size $a\ge11$
meeting every terminal block at most once, include the map
\begin{equation}\label{eq:generator}
 A_a\otimes\LL^{\otimes |F|}\longrightarrow h(Y_I),
           \qquad x\longmapsto D_F\cdot f_A^*x .
\end{equation}
Choose an ordering of $A$. The correspondence is given by the
transpose graph, with the indicated divisor factors on the target
and the sign projector on the source. Since each step drops at least
one label, $|F|\le n-a$.
\end{itemize}

\begin{proposition}\label[proposition]{prop:surj}
The map $u:P^{\rm src}\to h(Y_I)$ admits a right inverse.
\end{proposition}

\begin{proof}
We show surjectivity on Chow groups after taking the product with $T$,
in every degree with the indicated shifts. First restrict to $V$. On
the open with at most $d$ incident divisors the length-$d$ strata are
closed and disjoint. For $|F|=d$ the restriction of $D_F$ to this open
is the fundamental class of $V_F$ by Lemma~\ref{lem:flags}.
By \eqref{eq:flag} the Chow groups of $V_F\times T$ are generated
from $M_{P_d}\times T$. Apply Proposition~\ref{prop:open} there.
A subset of terminal blocks may be lifted by picking one mark in
each chosen block. By \eqref{eq:rest} lift its alternating classes
to the corresponding $Y_A\times T$. The description of $f_A$ on
$V_F$ and the projection formula show that \eqref{eq:generator} and
the Tate generator $D_F$ give all the pushforwards from $V_F\times T$
on this open. Localization, starting at $d=0$, proves surjectivity
on $V\times T$. The remaining classes from $Z\times T$ were treated
above. Taking $T=Y_I$ and lifting the diagonal gives a correspondence
$v$ with $uv=1$.
\end{proof}

\section{Scalar pairings and the Chow decomposition}\label{sec:split}

A split surjection from known motives can leave an unknown idempotent on
their direct sum. Here the pairing induced from the diagonal of $Y_I$
has scalar entries, so its image can be read off over $\Q$.

\begin{proposition}\label[proposition]{prop:pair}
View $u^tu$ as a map from $P^{\rm src}$ to
$(P^{\rm src})^\vee\otimes\LL^{\otimes n}$. With the identifications
of the label sets used above, each entry is zero or a rational multiple
of the identity between equal summands with equal twists.
\end{proposition}

\begin{proof}
For two generators indexed by $(F,A)$ and $(F',B)$ as in
\eqref{eq:generator}, put $a=|A|$, $b=|B|$. By the projection formula
and self-transposition of the sign projectors the entry is
\begin{equation}\label{eq:pair}
       (e_a\otimes e_b)(f_A,f_B)_*(D_F D_{F'}).
\end{equation}
By Lemma~\ref{lem:restriction} applied twice it suffices to compute
over $M_A\times M_B$. The inverse image of this open lies in $V$.
Expand the product on $V$ by Lemma~\ref{lem:flags}. For each resulting
flag closure it suffices to determine the pushforward of its fundamental
cycle on the indicated open. The restricted map is proper there by
base change. If the inverse image is nonempty on the closure, it meets
the dense stratum.

On that stratum the projections are described by two subsets $A',B'$
of the same set of $t$ terminal labels, of sizes $a,b$. If any
configuration factor in \eqref{eq:flag} has positive dimension, or
any terminal label is unused, the generic fiber has positive dimension.
The cycle then pushes to zero. The same holds if $A',B'$ are disjoint,
since one group of points can be translated relative to the other on
their common smooth elliptic curve. Each target remembers only the
isomorphism class of its own marked curve.

It remains to consider $q=|A'\cap B'|\ge1$ with
$t=a+b-q$ and all configuration factors points. Let
$g_A:M_A\to\M_{1,q}$ and $g_B:M_B\to\M_{1,q}$ forget to the
shared labels, with the identifications given by the terminal blocks.
The required pushforward on $M_A\times M_B$ is
\begin{equation}\label{eq:small}
            (g_A\times g_B)^*[\Delta_{\M_{1,q}}].
\end{equation}
Indeed the fiber product over $\M_{1,q}$ remembers an isomorphism of
the shared pointed curves. Its open where the two remaining sets of
labels are disjoint is $\M_{1,t}$.
This open is dense, since the additional points vary freely. The map
from the fiber product to the ordinary product is finite by finiteness
of the diagonal, and the $g$'s are smooth. Flat base change of the
diagonal pushforward gives \eqref{eq:small}. The dense common open
computes the same generic degree as the flag closure. In particular
for small $q$ this computation includes all isomorphisms of the shared
object, with their multiplicities.

If $q<a$ or $q<b$, equation~\eqref{eq:small} is pulled back by
forgetting a label on that side, hence is killed by alternation as
proved after \eqref{eq:config}. Otherwise the cycle is a relabeling
graph, giving a signed identity after projection. The dimension in
this case is $a=b=n-|F|-|F'|$. Since the dual of $A_b$ relative
to $\LL^{\otimes b}$ is itself, this is exactly the equality of
source and target twists.

For a Tate flag paired with an alternating generator there is just
one projection. The same dimension argument gives either zero or
a multiple of the fundamental class on the target open. Alternation
kills the latter. A class supported on $Z$ has image disjoint from
that open. Pairings between Tate classes are intersection numbers
in complementary codimensions and zero otherwise.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:general}\textup{(2)}]
Over $\Q$, $u^t$ is split injective with retraction $v^t$ by
Proposition~\ref{prop:surj}. Thus $u^tu$ factors as a split surjection
followed by a split injection, with middle object $h(Y_I)$.
By Proposition~\ref{prop:pair} we can perform rational row and column
operations within each type and twist to reduce the matrix to diagonal
identity and zero blocks. The sum of the sources of the identity blocks
is isomorphic to $h(Y_I)$. Indeed two factorizations of a map as a
split surjection followed by a split injection have canonically
isomorphic middle objects, by composing the respective sections and
surjections. This proves the claimed form over $\Q$. For $n=5$ use
the projective bundle formula.

We explain the extension to $S$ since it upgrades the decomposition
to every prime at once. For smooth projective $S$-schemes use
relative correspondences on fiber products with codimensions measured
using relative dimension. Composition uses the intersection product
for smooth schemes over a Dedekind base
\cite[Tags 0FC3 and 0FC9]{Stacks}.
Restriction to the generic point is full on these motives. One takes
closures of cycles and applies any specified projectors on the two sides.
Its kernel as an ideal of morphisms has square zero. In fact a cycle
class vanishing over $\Q$ vanishes over some nonempty open of $S$.
Localization expresses it as a sum of pushforwards from closed fibers.
In a composition of two such classes the flat pullbacks to the triple
product are still vertical. Their relative exterior product is zero by the
definition over a Dedekind base, hence so is their intersection by
diagonal Gysin pullback. This works also for twists and summands.

Lift the generic isomorphism from the sum in \eqref{eq:list} and
its inverse to relative correspondences. Both composites are identities
plus square-zero endomorphisms, hence invertible. This proves the
relative isomorphism.
\end{proof}

At $n=11$ the only alternating generator has empty flag and the full
label set. Its map is the inclusion of the given sign summand.
The pairing with all Tate generators vanishes, so the complementary
projector $1-e_{11}$ is Tate over $\Q$. Applying the lifting argument
to this projector gives the same assertion over $S$.

\section{Multiplicities and zeta functions}\label{sec:counts}

Write $\chi_c$ for the compactly supported Hodge characteristic, the
alternating sum in the Grothendieck group of rational mixed Hodge
structures. Set $L=[\Q(-1)]$ and for even $w\ge4$ put
\[
 {\mathsf S}_w=[H^1_!(\M_{1,1},\Sym^{w-2}\V)].
\]
The Eichler--Shimura isomorphism gives types $(w-1,0),(0,w-1)$,
each of dimension $\dim S_w$. Consequently the terms $L^j{\mathsf S}_w$
for nonzero cusp spaces can be distinguished from one another and
from the Tate terms by Hodge type. For $E_n=\chi_c(Y_n)$ the coefficient
of $-L^j{\mathsf S}_w$ is the multiplicity of
$A_{w-1}\otimes\LL^{\otimes j}$ in Theorem~\ref{thm:general}, and
the coefficient of $L^i$ is the multiplicity of $\LL^{\otimes i}$.

\subsection{The interior}
For $d\ge0$ write $V_d=\Sym^d\V$ with $V_0=1$ and $V_1=\V$.
Use $V_1 V_d=V_{d+1}+L V_{d-1}$ for $d\ge1$. The $L$-linear operation
$\mathcal E$ of taking compactly supported characteristic on
$\M_{1,1}$ satisfies
\[
 \mathcal E(V_0)=L,\qquad
 \mathcal E(V_d)=
 \begin{cases}
    0& d\text{ odd},\\
    -1-{\mathsf S}_{d+2}& d>0\text{ even}.
 \end{cases}
\]
This is the interior calculation of \cite[Section 2, Theorem 1 and
its proof]{CF}. An elliptic curve has relative class $1-V_1+L$.
Successively choosing the remaining marks after the origin removes
one section for each mark already chosen. By the projection formula,
\begin{equation}\label{eq:openchi}
 I_n=\chi_c(M_n)=
       \mathcal E\left(\prod_{i=0}^{n-2}(L-i-V_1)\right).
\end{equation}

\subsection{The boundary}
Write $(x)_{\underline d}=\prod_{j=0}^{d-1}(x-j)$ and define
\[
 B_{n,k}(c)=\sum_{P:\,|P|=k}
                   \prod_{D\in P}(L-c)_{\underline{|D|-1}},
\]
where $P$ runs over partitions of the $n$ labels. The following
recursion determines $E_n$ from terms of smaller index.
\begin{align}
 E_n={}& I_n+
 \frac12\left(\sum_{k=1}^n(k-1)!\,B_{n,k}(2)+B_{n,1}(0)+B_{n,2}(0)\right)
 \notag\\
 &+\sum_{k=1}^{n-1}\frac{B_{n,k}(1)}{L-1}
          \begin{cases}1&k\le5,\\ E_k&k\ge6.\end{cases}
 \label{eq:rec}
\end{align}

To verify the first line, fix a partition into components of a nodal
polygon. For $k\ge3$ the number of cyclic orders up to reversal is
$(k-1)!/2$. After ordering the flags on each component, fix one
mark at $1$ on $\G_m$. The other labels give the falling factorial
at $L-2$. For $k=1,2$ the two choices of flag orientation are related
by simultaneous inversion. Take the average of the ordinary and the
involution characteristics on the cover. The compactly supported
characteristic of $\G_m$ with trace of inversion is $L+1$, since
inversion exchanges the two omitted points of $\PP^1$. Each excluded
labeled section again subtracts one, as it is preserved over the action
on the base. This gives the terms $B_{n,k}(0)$.

For the second line use Lemma~\ref{lem:product}. Each block before
dilation gives the falling factorial at $L-1$. Normalizing one extra
coordinate gives a product decomposition with $\G_m$, so division by
$L-1$ is polynomial. This proves \eqref{eq:rec}, valid also for $n=5$.

\subsection{The elevenfold}
For reproducibility we give the arithmetic of the recursion. Start
with $B_{0,0}=1$ and set $B_{n,0}=0$ for $n>0$. Choosing the block
of a fixed label gives
\[
 B_{n,k}(c)=\sum_{b=1}^{n-k+1}\binom{n-1}{b-1}
                   (L-c)_{\underline{b-1}} B_{n-b,k-1}(c).
\]
For \eqref{eq:openchi} start with $V_0$ and at step $i$ replace each
$V_d$ by $(L-i)V_d-V_{d+1}-L V_{d-1}$, omitting the last term for
$d=0$. Through $n=11$ only $V_{10}$ contributes a cusp term, with
coefficient one in the last product. Table~\ref{tab:betti} gives
the Tate coefficients in ascending degree up to the middle. The
rest follow by duality. The accompanying script \texttt{anc/table.py}
evaluates the Tate polynomial at $L=2,\ldots,n+2$ and recovers its
coefficients by Newton interpolation. Its degree is at most $n$
by Theorem~\ref{thm:general}.

\begin{table}[ht]
\centering
\caption{Coefficients of $L^i$ in $E_n$ for $0\le i\le\lfloor n/2\rfloor$.}
\label{tab:betti}
\vspace{4pt}
\begin{tabular}{r|rrrrrr}
$n\backslash i$ &0&1&2&3&4&5\\ \hline
5 &1&1&1\\
6 &1&1&2&2\\
7 &1&22&29&50\\
8 &1&295&590&1066&1333\\
9 &1&3145&16048&25793&41915\\
10&1&29503&403196&846050&1443972&1820364\\
11&1&256565&8981479&33128987&57292269&87308464
\end{tabular}
\end{table}

\begin{proof}[Proof of Theorem~\ref{thm:eleven}]
The splitting of $1-e_{11}$ in Section~\ref{sec:split} and
\eqref{eq:rec} give the Tate multiplicities. The sign part realizes to
the parabolic cohomology of the one-dimensional cusp space generated
by $\Delta$. For any $p$ take $\ell\ne p$ and an auxiliary level prime to
$p$. The geometric Frobenius polynomial of this representation is
$1-\tau(p)t+p^{11}t^2$ in the convention $\det(1-t\,\mathrm{Frob}_p)$,
by \cite[Theorem 1.2.4 and Section 4.2]{Scholl}. Smooth proper base
change for $Y_{11}/S$ and the trace formula give \eqref{eq:zeta},
including at $2$ and $3$.
\end{proof}

Equivalently, as an identity of Euler products,
\[
                \zeta(Y_{11},s)=
           \frac{\prod_{i=0}^{11}\zeta(s-i)^{b_i}}{L(\Delta,s)}.
\]

\subsection{Holomorphic forms}
We derive \eqref{eq:hol} directly from the recursion. The result
agrees with the multiplicity in the description of the lowest weight
of the open moduli space by Canning, Larson and Payne
\cite[Proposition 2.2]{CLP}.

Fix $a$ with $S_{a+1}\ne0$, so $a\ge11$ is odd. Write $m_k$ for
the coefficient of $-{\mathsf S}_{a+1}$ without a Tate twist in $E_k$,
setting $m_k=0$ for $k<a$. Let $s(n,k)$ be the signed Stirling numbers
of the first kind, defined by
$(x)_{\underline n}=\sum_k s(n,k)x^k$.
The specialization $B_{n,k}(1)|_{L=0}$ equals $s(n,k)$, since a
block of size $b$ contributes the number $(b-1)!$ of cyclic orders
times the sign $(-1)^{b-1}$ of a cycle. We specialize the formal
multiplicity polynomials in $L$. In the multiplication rule
$V_1 V_d=V_{d+1}+L V_{d-1}$, setting $L=0$ gives $V_1^d=V_d$.
The corresponding coefficient in $I_n$ is therefore
$[X^{a-1}](-X)_{\underline{n-1}}=s(n-1,a-1)$.
The factor $1/(L-1)$ in \eqref{eq:rec} contributes $-1$ at $L=0$.
Moving the boundary sum to the left gives
\[
            \sum_{k=1}^n s(n,k)m_k=s(n-1,a-1).
\]
This triangular system has solution $m_k=\binom{k-1}{a-1}$, by taking
the coefficient of $x^{a-1}$ in
\[
           \sum_{k=1}^n s(n,k)(1+x)^{k-1}
              =\frac{(1+x)_{\underline n}}{1+x}
              =(x)_{\underline{n-1}} .
\]
Only untwisted sign summands contribute to type $(a,0)$ for $a>0$,
proving \eqref{eq:hol} also when the corresponding cusp space is zero.

As a first example beyond the elevenfold, the only possible
nondiagonal summands of $h(Y_{12})$ are $A_{11}$ and
$A_{11}\otimes\LL$. Their multiplicities are $11$ each, by
\eqref{eq:hol} and Poincar\'e duality. Thus the part of the numerator
of $Z(Y_{12,\F_p},t)$ coming from odd cohomology is
\[
 \big((1-\tau(p)t+p^{11}t^2)(1-p\tau(p)t+p^{13}t^2)\big)^{11}.
\]

\end{document}